\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=149mm,textheight=228mm,centering]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Singularities in the moduli of negative Einstein four-manifolds},
  pdfauthor={Xiangzhi Cao}}
\allowdisplaybreaks[2]
\newcommand{\stephead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathcal E_{-}}
\newcommand{\MM}{\mathcal M}
\newcommand{\OO}{\mathcal O}
\newcommand{\KE}{K\"ahler--Einstein}
\newcommand{\germ}[1]{(#1,0)}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Def}{Def}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Pic}{Pic}
\title[Singularities in negative Einstein moduli]{Singularities in the moduli of\\ negative Einstein four-manifolds}
\author{Xiangzhi Cao}
\thanks{Xiangzhi Cao, Nanjing Xiaozhuang University. Email: \href{mailto:aaa7756kijlp@163.com}{\texttt{aaa7756kijlp@163.com}}.}
\date{December 21, 2026. Revised December 23, 2026}
\begin{document}
\begin{abstract}
At a point of the moduli space of negative Einstein metrics on a
closed four-manifold, any finite number of branches of the same
dimension can meet in codimension two. Each branch contributes
one generator to the top local homology. In particular, the space
need not be locally an orbifold, even after division by all
diffeomorphisms. More generally, let $(Z,z)$ be the reduced complex
analytic germ of an affine scheme of finite type over $\Q$ at a
rational point. We realize $(Z,z)\times(\C^s,0)$, up to homeomorphism,
as a germ of the moduli space for $\Ric_g=-g$, with $s$ arbitrarily
large. Six moving branch divisors in Vakil's construction supply
the smooth parameters and exclude antiholomorphic automorphisms.
Four-dimensional holonomy rigidity then identifies the two moduli
germs, one of complex surfaces and one of Einstein metrics.
\end{abstract}
\maketitle

\section{A crossing in the space of metrics}

Remove the origin from a small disc in the complex line. What
remains is connected. Do the same with two discs, one on each
coordinate axis in $\C^2$, and we get two components.

Now take the product of each example with a ball about zero
in $\C^s$, $s>0$, and again delete just the origin. This time both spaces stay connected. In the
second example we can go from one branch to the other through
any remaining point of their common $s$-plane. How can we still
tell that there are two branches?

We shall encounter precisely this question in the space of Einstein
metrics. For a connected closed smooth four-manifold $M$ put
\[
 \EE(M)=\{g\in\operatorname{Met}(M)\mid \Ric_g=-g\}/\Diff(M).
\]
We give metrics the $C^\infty$ topology and $\EE(M)$ the quotient
topology. We keep no orientation, marking, or complex structure.

Besse \cite[\S12.10]{Besse} discusses singularities in Einstein
moduli. Schwahn and Semmelmann \cite[\S3.1, p.~17]{SS} ask whether
the space is always locally an orbifold. An obstructed deformation
by itself tells us little about this question. The equation $u^2=0$
has a nonzero tangent space at its only point, yet topologically it
gives just a point.

The crossing of the two axes is different. It has two independent
classes in top local homology. The extra coordinates shift their
degree by $2s$ and leave their number alone. We shall see that an
orbifold chart allows at most one such class. How do we realize the
crossing in $\EE(M)$? We shall do it as part of a more general
construction.

Let $V$ be an affine scheme of finite type over $\Q$, let $v\in V(\Q)$,
and write $(Z,z)$ for the germ at $v$ of the reduced complex analytic
space associated with $V_{\C}$. We use its classical topology.

\begin{theorem}\label{main}
For every such $(Z,z)$ there are connected closed smooth
four-manifolds $M_j$, metrics $g_j$ on them with $\Ric_{g_j}=-g_j$,
and integers $s_j\geq 0$ tending to infinity such that
\begin{equation}\label{model}
  (\EE(M_j),[g_j])\ \cong_{\rm top}\
  (Z,z)\times\germ{\C^{s_j}} .
\end{equation}
The $M_j$ may be chosen pairwise nondiffeomorphic. With their complex
orientations they satisfy $\tau(M_j)\to-\infty$, where $\tau$ is the
signature. Each $g_j$ is \KE{} and has full isometry group
$(\Z/2\Z)^3$.
\end{theorem}

The dimension of the manifold is always four. The number of free
complex coordinates, on the other hand, is determined by the
construction. We can make it large without prescribing its exact
value. The comparison in \eqref{model} is topological.

For the example above use $z_1z_2=0$ at the origin. To get $r$
branches replace this curve by the union of the $r$ coordinate
axes in $\C^r$.

\begin{corollary}\label{pure}
For each $r\geq 2$ there are a closed four-manifold $M$, a point
$p\in\EE(M)$, and an even integer $d\geq2$ such that the germ at
$p$ is homeomorphic to the germ at the origin of $r$ copies of
$\R^d$ glued along a common linear $\R^{d-2}$. In particular,
\[
 H_d\big(\EE(M),\EE(M)\setminus\{p\};\Q\big)\simeq\Q^r.
\]
There is no orbifold chart about $p$.
\end{corollary}

Away from the intersection, a small open ball on any one of these
branches has dimension $d$. Thus counting dimensions there would
give no hint of the crossing. In Corollary~\ref{mixed} we arrange
for the dimensions themselves to distinguish the branches. Both
examples persist under the unit-volume normalization.

\subsection*{What happens to the extra variables?}
Vakil's universality theorem
\cite[Main Theorem~1.1, M2a--c]{Vakil} lets us prescribe a singularity
up to smooth equivalence. In local analytic coordinates this gives
an isomorphism of the form
\[
 (B,0)\times(\C^a,0)\simeq (Z,z)\times(\C^b,0).
\]
Here $B$ is the reduced deformation germ of a surface with a marked
divisor. If $a$ were zero, this would be just the form we want.
When $a>0$ the factor $\C^a$ is on the wrong side of the
isomorphism.

We can use it where it stands. On the marked surface choose six
more curves, free to move in their linear systems. For the
resulting covers $X_m$ the reduced coarse moduli space $\MM$ of
canonically polarized surfaces has germs
\[
  (\MM,[X_m])\simeq (B,0)\times(\C^{N_m},0),
  \qquad N_m\longrightarrow\infty .
\]
As soon as $N_m\geq a$, take the first $a$ new coordinates together
with $B$. The first isomorphism replaces that whole product by
$(Z,z)\times(\C^b,0)$. The other $N_m-a$ coordinates have been
left alone. This accounts for the exponent $s=N_m-a+b$ in the
theorem without any cancellation of smooth factors.
Section~\ref{sec:covers} proves that all these parameters survive
the passage to coarse moduli.

\subsection*{What does the metric remember?}
Forgetting the complex structure of a normalized \KE{} surface
always identifies $X=(M,J)$ with its conjugate $(M,-J)$. Could
this identification fold two of our branches together?

The six curves have a second use. We can choose them so that $X_m$
and $\overline{X_m}$ represent distinct points of coarse moduli
(Section~\ref{sec:real}). We can then keep a neighborhood of one
disjoint from a neighborhood of the other. A signature calculation
will rule out any further choice of parallel complex structure.

There is also a question in the other direction. Could a branch of
Einstein metrics through $[g_{X_m}]$ escape this description?
Four-dimensional holonomy rigidity \cite[Theorem~6.13]{SS} supplies
a parallel complex structure for each nearby Einstein metric.
In Section~\ref{sec:recover} we choose the sign that brings it
close to the original one and prove the local homeomorphism.
Section~\ref{sec:examples} returns to the crossing.

The distinction between a neighborhood and its infinitesimal
directions is relevant here. Krishna's announced realization of
quadratic cones \cite{Krishna} concerns integrable directions in
complex dimension at least three. Our question concerns the topology
of the quotient in real dimension four.

\section{Moving divisors and the number of smooth parameters}
\label{sec:covers}

We make two choices, and their order matters. First we choose a
configuration of points and lines in the plane. Its incidences
determine the germ $(B,0)$ and fix the number of extra coordinates
we need. Only then do we choose the six moving curves. By increasing
a single integer $m$ we can give these curves as many parameters
as we need without changing $B$.

We write line bundles additively and use the numbering of the arXiv
versions of \cite{LV,Manetti,Vakil}. Each deformation comes with an
identification of its central fiber, and the divisors in a labeled
family keep their labels. We shall indicate when we forget the
marking.

\subsection{The fixed part of the construction}

\begin{lemma}\label{fixed}
Given $(Z,z)$ as in Theorem~\ref{main}, there are a blow-up $Y$ of
$\PP^2$ at finitely many distinct points, a smooth, possibly
disconnected divisor $C$ on $Y$, and a reduced deformation germ $B$
of the marked pair $(Y,C)$ such that
\begin{equation}\label{stable}
  \germ{B}\times\germ{\C^a}\ \simeq\
  (Z,z)\times\germ{\C^b}
\end{equation}
analytically for some nonnegative integers $a,b$. The blow-up points
include a projective frame, and $H^0(Y,T_Y)=0$.
\end{lemma}

\begin{proof}
We first prove the product formula for the germ of a configuration
in the plane. We then blow up the points of the configuration and show
how to reverse the operation in families.

\stephead{Smooth morphisms and products}
Write equations for $V$ and coordinates for $v$ over $\Q$. Inverting
finitely many integers gives a model of finite type over $\Z$ with a
point of residue field $\Q$ in its generic fiber. Lee and Vakil
\cite[Definition~1.2 and Theorem~1.3]{LV} connect this pointed scheme
to a pointed incidence scheme by a finite chain of smooth morphisms.
The arrows may point either way.

To pass to analytic germs we need compatible complex points all
along the chain. Start with $\Q\subset\C$. Going with an arrow, we
restrict the embedding of the residue field. Going against it, we
must extend the embedding. We can do so because the larger field
is finitely generated over the smaller one and $\C$ is algebraically
closed of infinite transcendence degree over $\Q$.

After base change to $\C$, the local \'etale description of a smooth
morphism identifies it analytically near our points with projection
from a product with a polydisc. This works even over a singular base
and remains true on taking reductions. The direction of the arrows
explains why extra factors occur on both sides. Suppose two germs map
smoothly to a third with relative dimensions $d$ and $e$. Multiply
the first by $(\C^e,0)$ and the second by $(\C^d,0)$. Both products
are now the third germ times $(\C^{d+e},0)$. In this way we can
follow the chain in either direction, adjoining a factor to one
side or the other at each step. We obtain \eqref{stable} with the
reduced incidence germ in place of $(B,0)$.

\stephead{The configuration and the pair}
Write $p_i$ for the labeled points and $\ell_j$ for the labeled
lines. The first four points form a fixed projective frame. The
points are distinct, the lines are distinct, and every two lines
meet at one of the $p_i$. Blow up the $p_i$ to obtain $Y$, with
exceptional curves $E_i$. Write $C_j$ for the strict transform of
$\ell_j$ and put $C=\sum_j C_j$. The blow-up separates any two
lines through $p_i$, for they meet $E_i$ at different points.
Thus the $C_j$ are disjoint smooth rational curves.

Where has the incidence information gone? The curves $C_j$ no
longer meet one another, but we can still tell which ones meet
each $E_i$. This is the key to the inverse in Vakil's \'etale
comparison \cite[Proposition~3.2]{Vakil}.

Indeed, in a deformation of the pair we can recover the exceptional
curves first. Each $E_i$ has normal bundle $\OO_{\PP^1}(-1)$. Its
$H^1$ vanishes, so $E_i$ extends across an infinitesimal extension
of the base. Its $H^0$ vanishes, so the extension is unique.
Contracting these disjoint curves in the family gives a deformation
of the plane with marked sections. The plane is rigid, and the four
frame sections fix the projective coordinates uniquely. The central
fiber labels the components of $C$. Each has degree one after
contraction, and its transverse intersections with the $E_i$ recover
precisely the prescribed incidences. Nonincidence persists by
openness.

We have kept the marking throughout. Thus we can take the full
analytic incidence germ $(B^{\rm full},0)$ as the deformation germ
of the pair. Taking $B=(B^{\rm full})_{\rm red}$ gives
\eqref{stable}.

The frame also rules out infinitesimal automorphisms. A holomorphic
vector field on $Y$ descends off the centers and extends across them
by holomorphic extension in codimension two. Its normal component
along $E_i$ vanishes since $H^0(E_i,N_{E_i/Y})=0$. Its local flow
therefore preserves each $E_i$, so the descended field vanishes at
each $p_i$. A projective vector field vanishing at a frame is zero.
Hence $H^0(Y,T_Y)=0$.
\end{proof}

\subsection{The abelian covers}

Fix $Y,C,B$ as in Lemma~\ref{fixed} and a very ample divisor $H$
on $Y$. For each positive integer $m$ put
\[
 A=C+2mH,\qquad G=(\Z/2\Z)^3 .
\]
Why six moving curves? Each of the seven nonzero elements of $G$
labels a branch divisor, and we reserve one label, $\sigma_0$, for
$C$. Put $D_{\sigma_0}=C$ and, by convention, $D_0=0$. For the six
remaining labels choose independent members of $|A|$, which we
also denote by $D_1,\ldots,D_6$.

For large $m$ the system $|A|$ is very ample. Start with $C$ and
choose one curve at a time. Require each new curve to meet every
earlier component transversely and to miss the finite set of earlier
intersections. Bertini's theorem gives a nonempty open set of tuples
with these properties and with all six curves smooth and irreducible.
Put $D=C+\sum_{i=1}^6D_i$.

The factor two in $2mH$ takes care of divisibility. Represent the
values of a character $\chi:G\to\Z/2\Z$ by $0$ and $1$. A nonzero
character takes the value $1$ four times. We must halve the sum of
the corresponding four divisor classes. In $\Pic(Y)$ the sum is
$4A$ if the four omit $C$, and $3A+C$ if they include it. Put
$L_0=0$ and, for $\chi\ne0$,
\[
 L_\chi=
 \begin{cases}
 2A=2C+4mH, &\chi(\sigma_0)=0,\\
 \tfrac12(3A+C)=2C+3mH,&\chi(\sigma_0)=1 .
 \end{cases}
\]
Thus $2L_\chi=\sum_{\sigma}\chi(\sigma)D_\sigma$ in $\Pic(Y)$.
The formulas give integral halves. They are unique because the
Picard group of the blow-up is free on the pullback of the line
class and the exceptional classes.

Pardini's construction \cite{Pardini}, in the form of
\cite[Proposition~4.1 and Example~4.2]{Vakil}, gives a finite flat
cover $\pi:X\to Y$ of degree eight with group $G$. The inertia
group along $D_\sigma$ is generated by $\sigma$. At a double point
the two generators are distinct and nonzero, hence independent over
$\Z/2\Z$. The local models over a smooth point of the branch divisor
and over a double point are, respectively,
\[
 (u,v)\longmapsto(u^2,v),\qquad
 (u,v)\longmapsto(u^2,v^2).
\]
In particular $X$ is smooth. At each point the direct sum of the
inertia groups of the branches through it maps injectively into $G$.
This is local simplicity. Over the whole branch divisor the inertia
groups together generate $G$, the total ramification condition in
\cite{FP}.

The character decomposition
$\pi_*\OO_X=\bigoplus_\chi\OO_Y(-L_\chi)$ lets us check
connectedness. For large $m$ each $L_\chi$ with $\chi\ne0$ is
ample, so only the trivial character contributes global sections.
Thus $H^0(X,\OO_X)=H^0(Y,\OO_Y)=\C$, and $X$ is connected.

The same local models give $\pi^*D=2R$ and $K_X=\pi^*K_Y+R$,
where $R$ is the reduced ramification divisor. Eliminating $R$ gives
\begin{equation}\label{can}
 2K_X=\pi^*(2K_Y+D).
\end{equation}
The class $2K_Y+D=2K_Y+7C+12mH$ is ample for large $m$.
Its pullback under a finite map is ample, and so is $K_X$.

\subsection{Counting the free parameters}

Let $(\MM,[X])$ denote the reduced analytic germ of the coarse
moduli space of smooth canonically polarized surfaces at $X$.
The six moving curves appear to contribute $6\dim|A|$ parameters
in addition to those of the pair. This count might err in either
direction. We might miss deformations of $X$ that do not come from
the branch data. Or we might count distinct parameters that an
automorphism identifies.

\begin{proposition}\label{param}
For all sufficiently large $m$ and general choices of the six members
of $|A|$, one has $\Aut(X)=G$ and
\begin{equation}\label{def}
  (\MM,[X])\simeq \germ{B}\times \germ{\C^{N_m}},
  \qquad N_m=6\big(h^0(Y,\OO_Y(A))-1\big).
\end{equation}
Here $\Aut(X)$ denotes the group of holomorphic automorphisms.
\end{proposition}

\begin{proof}
We first count the parameters of the branch data. We then compare
the deformations of the branch data and of the cover, first over
local Artin bases and then analytically. Only at the end do we
divide by automorphisms and take reductions.

\stephead{Step 1. The six relative linear systems}
The family of blow-ups over $B^{\rm full}$ carries both the pullback
of the line class and the exceptional divisors. Expressing $H$ in
this basis extends it to the family. The relative divisor $C$ then
gives an extension of $A=C+2mH$.

For a given deformation of the pair, how much freedom do we have
in lifting a divisor in $|A|$? Consider the line bundle first.
For a small extension of local Artin $\C$-algebras with kernel $I$,
the kernel of restriction on sheaves of units is
$1+I\otimes_\C\OO_Y\simeq I\otimes_\C\OO_Y$ additively. In the
cohomology sequence $H^2(Y,\OO_Y)=0$ gives existence of a lift of
the line bundle class and $H^1(Y,\OO_Y)=0$ gives uniqueness. Both
groups vanish because $Y$ is rational. Induction gives the same
conclusion over any local Artin base.

All the freedom, then, lies in the section. For large $m$, Serre
vanishing gives $H^i(Y,\OO_Y(A))=0$ for $i>0$. By cohomology and
base change the direct image $\mathcal V$ of the extended line
bundle is locally free of rank $h^0(Y,\OO_Y(A))$ near the central
point, and its formation commutes with base change. A lift of the
divisor gives a section of the lifted line bundle up to an invertible
scalar. Conversely, by flatness a section lifting the central one
cuts out a relative effective Cartier divisor. Thus the projective
bundle of lines in $\mathcal V$ parametrizes these divisors.

For the six labeled divisors take the sixfold fiber product of this
bundle over $B^{\rm full}$. Its germ $(T,0)$ at our tuple parametrizes
the branch data. Smoothness and transversality impose no further
conditions on the germ, since both are open. No change of marking
inducing the identity on the central fiber removes a parameter,
since $H^0(Y,T_Y)=0$. Trivializing $\mathcal V$ locally and taking
an affine chart about each of our six points gives
\[
 (T,0)\simeq (B^{\rm full},0)\times\germ{\C^{N_m}} .
\]

\stephead{Step 2. The deformations of the cover}
Does this family account for every infinitesimal deformation of
$X$? The comparison in \cite[Theorem~4.5(b)]{Vakil} rests on
Manetti's theorem on locally simple covers. We check the hypotheses
of \cite[Corollary~3.14]{Manetti}. We already know that $Y$ is a
smooth surface with $H^0(Y,T_Y)=0$. For $\chi\ne0$, local freeness
of $\Omega_Y^1$ and Serre duality give
\begin{align*}
 \operatorname{Ext}^1_Y(\Omega_Y^1,\OO_Y(-L_\chi))
   &= H^1(Y,T_Y\otimes\OO_Y(-L_\chi))\\
   &\simeq H^1(Y,\Omega_Y^1\otimes\OO_Y(K_Y+L_\chi))^\vee,\\
 H^1(Y,\OO_Y(-L_\chi))
   &\simeq H^1(Y,\OO_Y(K_Y+L_\chi))^\vee .
\end{align*}
Since $L_\chi=2C+kmH$ with $k=3$ or $4$, Serre vanishing applies
to both groups on the right for large $m$. Multiplication by a nonzero
section of $L_\chi$ embeds $H^0(Y,T_Y\otimes\OO_Y(-L_\chi))$ in
$H^0(Y,T_Y)=0$. Finally let $\sigma\in\ker\chi$. The class of
$D_\sigma$ is $0$, $C$, or $A$. In each case
$(D_\sigma-L_\chi)\cdot H<0$ for large $m$. No effective divisor
has negative intersection with $H$, so
$H^0(Y,\OO_Y(D_\sigma-L_\chi))=0$. One bound on $m$ suffices for
the finitely many characters and labels.

Manetti's corollary now gives $H^0(X,T_X)=0$ and an isomorphism
of prorepresentable functors
\[
 \Def\big(Y,(D_\sigma)_{\sigma\ne0}\big)
       \ \longrightarrow\ \Def(X).
\]
This compares deformations over every local Artin $\C$-algebra,
including those with nilpotents. GAGA identifies the algebraic
and analytic infinitesimal deformations here. Indeed $H$ extends
over infinitesimal deformations of $Y$ by Step~1, and $K_X$ extends
over deformations of $X$ as the relative canonical bundle. Both
extensions remain ample, so suitable powers give projective
embeddings over the Artin base.

\stephead{Step 3. From formal to analytic equivalence}
So far we have compared completed local rings. We want an analytic
map that induces this very comparison. To construct it we must
form the cover in families.

Work on the relative surface over $T$, writing $D_\sigma$ also for
the relative divisors. The tautological lines on our projective
charts are trivial. Thus the line bundles of the six moving divisors
are all isomorphic, locally over $T$, to the chosen extension of $A$.

The choices for different characters must be compatible with
multiplication. Choose a basis $\chi_1,\chi_2,\chi_3$ of the
character group and use the relative formulas above to choose the
three isomorphisms
$2L_{\chi_i}\simeq\sum_\sigma\chi_i(\sigma)D_\sigma$. For the
remaining choices write $\chi=\sum_i e_i\chi_i$, $e_i\in\{0,1\}$,
and put
\[
 L_\chi=\sum_i e_iL_{\chi_i}
 -\sum_\sigma
   \left\lfloor\frac{\sum_i e_i\chi_i(\sigma)}{2}\right\rfloor D_\sigma.
\]
Each integer part counts the pairs discarded when we reduce the sum
of character values modulo two. In particular
\[
 L_\chi+L_\eta-L_{\chi+\eta}
       =\sum_\sigma\chi(\sigma)\eta(\sigma)D_\sigma .
\]
If $s_\sigma$ cuts out $D_\sigma$, we therefore multiply the
$\chi$ and $\eta$ summands of $\bigoplus_\chi\OO(-L_\chi)$ into the
$\chi+\eta$ summand using the section
$\prod_\sigma s_\sigma^{\chi(\sigma)\eta(\sigma)}$. To check
associativity, follow a single $s_\sigma$ through a triple product.
Its exponent is the integer part of half the sum of the three
values at $\sigma$, whichever two factors we multiply first.
The relative spectrum of this finite locally free algebra is our
analytic family of covers with central fiber $X$.

Let $(K,0)$ be the full Kuranishi germ of $X$. The family induces
an analytic map $(T,0)\to(K,0)$. By Step~2 its map on completed
local rings is an isomorphism. In particular the tangent map is an
isomorphism. This lets us use the inverse function theorem in the
ambient spaces even though the germs themselves may be singular.

Indeed, embed both germs minimally in copies of $(\C^e,0)$, where
$e$ is their common tangent dimension. Lift the coordinate functions
of our map to obtain an ambient map. Its differential is invertible,
so the inverse function theorem identifies the two ambient spaces.
The defining ideals now lie in a single convergent local ring.
They agree after completion, hence agree by faithful flatness of
completion. This proves $(T,0)\simeq(K,0)$ analytically.

\stephead{Step 4. Forgetting the marking}
Two questions remain. Which holomorphic automorphisms does $X$
have? How do they act on $(K,0)$?

For the first question we follow \cite[Theorem~4.5(d)]{Vakil}.
Embed $Y$ by $H$ in $\PP^{n-2}$ and apply \cite[Theorem~4.6]{FP}
to the moving curve $D_1$, whose ramification index is two. To
check the two positivity hypotheses, write
\[
 A-2nH=C+(2m-2n)H,\qquad
 K_Y-nH+\tfrac12 D\ \sim_{\Q}\ K_Y+\tfrac72 C+(6m-n)H .
\]
For large $m$ the first class is base point free and the second
is ample. The theorem gives $\Aut(X)=G$ for general $D_1$ with
the other curves fixed in general position. Every fiber carries a
faithful action of $G$, so the number of automorphisms is smallest
when this equality holds. Upper semicontinuity of that number
\cite[Corollary~4.5]{FP} gives a nonempty open set of such tuples
in $|A|^6$.

For the second question, recall that $X$ is its own canonical model
since $K_X$ is ample. Its analytic coarse moduli germ before
reduction is the quotient of $(K,0)$ by $\Aut(X)$
\cite[Remark~26]{Cat}. The important point is that every $g\in G$
acts on the entire family of Step~3 over the identity of $T$.
It acts by the sign $(-1)^{\chi(g)}$ on the $\chi$ summand. Hence
changing the central marking by $g$ gives an isomorphic marked
deformation over every Artin base. By prorepresentability the action
on the completed local ring of $K$ is trivial. The analytic local
ring embeds in its completion, so the action on $(K,0)$ is trivial
as well. The quotient retains every parameter of Step~1. Taking
reductions gives \eqref{def}.
\end{proof}

\begin{remark}\label{absorb}
We can now see the point of fixing the configuration first. The
integers $a$ and $b$ in \eqref{stable} are independent of $m$,
whereas Riemann--Roch on the rational surface $Y$ and the vanishing
in Step~1 give
\[
 N_m=3A\cdot(A-K_Y)=12m^2H^2+O(m).
\]
Since $H^2>0$, eventually $N_m\geq a$. We can therefore write the
right side of \eqref{def} as
\[
 \big((B,0)\times(\C^a,0)\big)\times(\C^{N_m-a},0)
\]
and apply \eqref{stable} to the product in parentheses. We obtain
\begin{equation}\label{abs}
 (\MM,[X])\simeq (Z,z)\times\germ{\C^{s_m}},
 \qquad s_m=N_m-a+b .
\end{equation}
No cancellation theorem for singular germs is needed.
\end{remark}

\section{Excluding additional identifications}\label{sec:real}

Could the signature alone rule out an antiholomorphic automorphism?
On a complex surface, conjugation reverses the orientation of each
of the two complex coordinate lines. It therefore \emph{preserves}
the real orientation of the surface. We shall use the signature to
exclude a reversal of orientation. To exclude antiholomorphic
automorphisms we need the freedom to choose the branch curves.

\begin{lemma}\label{sig}
With the complex orientation, the above covers have signature
\begin{equation}\label{sigformula}
 \tau(X)=8\tau(Y)-2\big(C^2+6A^2\big).
\end{equation}
In particular their signatures tend to $-\infty$.
\end{lemma}
\begin{proof}
Each double point contributes to both $K_X^2$ and $2e(X)$.
We shall see that the contributions are equal. Let $P$ be the
number of double points. By transversality and the absence of
triple points,
\[
 P=\sum_{\sigma<\rho}D_\sigma\cdot D_\rho,
\]
where we order the seven labels arbitrarily. We use Euler
characteristic $e$ with compact supports so that we can add the
contributions of the different strata. On compact spaces this is
the ordinary Euler characteristic.

Start with the disjoint union of the branch curves. Each double
point of $D$ occurs twice in this union. Deleting both copies gives
$e(D_{\rm sm})=\sum_\sigma e(D_\sigma)-2P$. Restoring one copy
gives $e(D)=\sum_\sigma e(D_\sigma)-P$. Hence
$e(Y\setminus D)=e(Y)-\sum_\sigma e(D_\sigma)+P$.
A fiber has eight points off $D$, four over $D_{\rm sm}$, and
two over each double point. Thus
\begin{align*}
 e(X)&=8\Big(e(Y)-\sum_\sigma e(D_\sigma)+P\Big)
        +4\Big(\sum_\sigma e(D_\sigma)-2P\Big)+2P\\
     &=8e(Y)-4\sum_\sigma e(D_\sigma)+2P .
\end{align*}
By adjunction $e(D_\sigma)=-D_\sigma\cdot(K_Y+D_\sigma)$.
For $C$ we sum over its disjoint components. Using \eqref{can}
and $D^2=\sum_\sigma D_\sigma^2+2P$, we obtain
\begin{align*}
 K_X^2&=8K_Y^2+8K_Y\cdot D+2\sum_\sigma D_\sigma^2+4P,\\
 2e(X)&=16e(Y)+8K_Y\cdot D+8\sum_\sigma D_\sigma^2+4P .
\end{align*}
Subtracting cancels both $4P$ and $8K_Y\cdot D$. The signature
formula $3\tau=K^2-2e$ on each surface and the identity
$\sum_\sigma D_\sigma^2=C^2+6A^2$ give \eqref{sigformula}.
Since $A^2=4m^2H^2+O(m)$, the signatures tend to $-\infty$.
An orientation-reversing diffeomorphism would identify the
intersection form with its negative and force the signature to
vanish. For large $m$ this is impossible.
\end{proof}

\begin{lemma}\label{real}
For each sufficiently large $m$, the six moving divisors can be
chosen to satisfy Proposition~\ref{param} and to make $X$ admit
no antiholomorphic automorphism.
\end{lemma}
\begin{proof}
As we vary the six curves, the cover $X$ changes but the surface
$Y$ stays fixed. We shall show that an antiholomorphic automorphism
of $X$ would induce one of only countably many maps on $Y$. For
each such map we can then ask which choices of the six curves it
permits.

\stephead{Descent}
Take a tuple as in Proposition~\ref{param} and suppose $u$ is an
antiholomorphic automorphism of its cover $X$. Conjugation by $u$
takes holomorphic automorphisms to holomorphic automorphisms. Thus
$u$ normalizes $\Aut(X)=G$ and descends to a map $\psi$ of $Y=X/G$.
To see that $\psi$ is antiholomorphic even along the branch divisor,
compose $u:X\to\overline X$ with the conjugate cover
$\overline X\to\overline Y$. The resulting holomorphic map is
constant on $G$-orbits and hence factors holomorphically through the
analytic quotient $Y$. The same argument applies to the inverse.

The points with nontrivial stabilizer map onto the branch locus,
so $\psi$ preserves that locus. How can we distinguish the six
moving curves from the components of $C$ without their labels?
The map $\psi$ preserves self-intersection. Indeed it preserves the
ambient orientation and reverses both curve orientations in the
intersection pairing. For large $m$ the number $A^2$ exceeds the
self-intersection of every component of $C$. Thus $\psi$ permutes
the six moving curves.

\stephead{Counting the possible maps}
We first count the holomorphic automorphisms of $Y$. They act
faithfully by inverse pullback on the integral Picard lattice.
Indeed, an element of the kernel fixes the class of each $E_i$.
It must then fix $E_i$ itself. Any effective representative of the
class meets $E_i$ negatively and hence contains it. The remainder
is effective and linearly trivial, so it is zero.

The automorphism also preserves the complete linear system of the
pullback of a line. Since this system defines the blow-down, the
automorphism descends to a projectivity fixing every $p_i$. Four
of these points form a frame. Thus the projectivity is the identity,
and so is its lift.

Consequently $\Aut(Y)$ embeds in a group of integral matrices of
fixed size and is at most countable. The same bound holds for the
antiholomorphic automorphisms. If there is even one, composition
with it gives a bijection between the two sets.

\stephead{Choosing the curves}
Fix an antiholomorphic automorphism $\psi$ of $Y$ and a permutation
$\nu$ of the six indices. We must avoid the tuples in $|A|^6$ for
which
\begin{equation}\label{bad}
 \psi(D_i)=D_{\nu(i)}\qquad (1\leq i\leq6).
\end{equation}
Transporting and conjugating meromorphic functions shows that $\psi$
takes linearly equivalent divisors to linearly equivalent divisors.
If $\psi$ does not preserve the class $A$, there are no such tuples.
Otherwise transporting and conjugating sections induces an
antiholomorphic projective transformation of $|A|$. The locus
\eqref{bad} is then closed in the classical topology.

To see that it has empty interior, vary just one curve. If
$\nu(i)\ne i$, keep $D_{\nu(i)}$ fixed and vary $D_i$. At most
one choice of $D_i$ works. If $\nu$ is the identity, an open set of
solutions would give an open set of fixed points in $|A|$. At any
of these points the differential would be both the identity and
complex antilinear, which is impossible since $\dim|A|>0$.

There are only countably many pairs $(\psi,\nu)$. By the Baire
category theorem the corresponding closed sets with empty interior
cannot cover the nonempty open set of Proposition~\ref{param}.
Choose a tuple there outside their union. Its cover has the
required property.
\end{proof}

\section{Recovering the complex surface locally}\label{sec:recover}
How much of a complex surface can we recover from its metric?
For the moment we can forget how the surface was constructed.
Let $X=(M,J)$ be any connected compact complex surface with
\[
 K_X\ \text{ample},\qquad \tau(M)\ne0,\qquad
 X\not\simeq\overline X.
\]
The first hypothesis gives, by Aubin and Yau \cite{Aubin,Yau},
a unique \KE{} metric $g$ with $\Ric_g=-g$. The second will
leave us just two possibilities for $J$ once we know $g$. The
third will separate these possibilities in moduli. Our aim is to
recover a whole neighborhood of $[X]$ from a neighborhood of $[g]$
in the quotient by all diffeomorphisms.

\subsection{The parallel complex structures of a metric}

To see why the signature enters, take the product of two closed
oriented surfaces of curvature $-1$. The product metric $h$ satisfies
$\Ric_h=-h$. If $J_i$ denotes rotation through a right angle on the
$i$th surface, both
\[
 J_1\oplus J_2 \qquad\text{and}\qquad J_1\oplus(-J_2)
\]
are parallel and orthogonal. They agree on one factor and disagree
on the other. The signature of the product is zero. The proof
below shows how this example arises locally whenever two such
structures induce opposite orientations.

\begin{lemma}\label{parallel}
Let $M$ be a connected closed oriented four-manifold with
$\tau(M)\ne0$. If $\Ric_h=-h$, then $h$ admits at most one pair
$\{I,-I\}$ of parallel orthogonal complex structures, even when we
allow both orientations.
\end{lemma}
\begin{proof}
Let $I_1,I_2$ be two such structures and
$\omega_i=h(I_i\,\cdot,\cdot)$ their parallel two-forms.
Choose the orientation induced by $I_1$. In an orthonormal frame
adapted to $I_1$ its two-form has the expression
$e^1\wedge e^2+e^3\wedge e^4$. In particular $\omega_1$ is
self-dual and has length $\sqrt{2}$.

\stephead{The same orientation}
Suppose $\omega_2$ is also self-dual. If the two forms are
independent anywhere, they are independent everywhere, since their
inner products are constant. Gram--Schmidt then gives two parallel
orthonormal sections of the oriented rank-three Euclidean bundle
$\Lambda^+$. Their cross product supplies the third. This parallel frame
would make the connection on $\Lambda^+$ flat.

To see the consequence for the curvature operator, identify skew
endomorphisms with two-forms. In
$\mathfrak{so}(4)=\Lambda^+\oplus\Lambda^-$ the two ideals commute.
Thus the curvature on $\Lambda^+$ acts by the commutator with
the self-dual part of $R_h(u,v)$. The adjoint action of
$\Lambda^+$ on itself is faithful. Flatness would therefore make
that part zero for every $u,v$. In particular the self-dual
diagonal block of the curvature operator would vanish. But this
block is
\[
 W^++\frac{\operatorname{Scal}_h}{12}\operatorname{Id}_{\Lambda^+}.
\]
Its trace is $-1$, since $W^+$ is trace free and
$\operatorname{Scal}_h=-4$. We conclude that the forms are proportional.
Their equal lengths and connectedness give $\omega_2=\pm\omega_1$
with constant sign, hence $I_2=\pm I_1$.

\stephead{Opposite orientations}
Now $\omega_2$ is anti-self-dual, so $I_1$ and $I_2$ commute.
The product $P=I_1I_2$ is symmetric and parallel, and $P^2=1$.
If $P$ were $\pm1$ then $I_2=\mp I_1$, which gives the same
orientation in complex dimension two. Thus both eigenspaces are
nonzero. They are $I_1$-invariant, so each has real dimension two.

The two orthogonal parallel distributions give a local Riemannian
product of two surfaces. In an adapted orthonormal frame the
curvature matrix $\Omega$ has two skew $2\times2$ blocks. Their
independent entries are multiples of $e^1\wedge e^2$ and
$e^3\wedge e^4$, respectively. Each squares to zero under wedge
product, and the matrix trace contains no cross term. It follows that
\[
 p_1(TM,h)=-\frac{1}{8\pi^2}\operatorname{tr}(\Omega\wedge\Omega)=0 .
\]
The signature formula $3\tau(M)=\int_M p_1(TM,h)$ contradicts
$\tau(M)\ne0$.
\end{proof}

\subsection{Dependence of the normalized metric on the deformation}
By \cite[Remark~26]{Cat} the finite group $\Aut(X)$ acts on the
Kuranishi germ with quotient the coarse germ. Differentiable
markings on the reduced base give a family of integrable complex
structures on $M$ continuous in the $C^\infty$ topology.

How can we use the implicit function theorem when the parameter
space itself may be singular? Following \cite[p.~19 of the preprint]{Sch},
we first give our parameters more freedom. We allow an arbitrary
endomorphism and an arbitrary two-form close to $J$ and $\omega$,
where $\omega$ is the K\"ahler form of $g$. Only after solving an
equation on this open set shall we restrict to the given family.

\begin{lemma}\label{continuous}
If $I$ is an integrable complex structure sufficiently close to
$J$, its normalized negative \KE{} metric depends continuously
on $I$ in the $C^\infty$ topology. In particular this holds on a
reduced singular deformation base.
\end{lemma}
\begin{proof}
We keep the volume form $\Omega_0=\omega^2$ fixed throughout the
argument. It gives us a reference form for each nearby complex
structure.

\stephead{The reference form}
In $I$-holomorphic coordinates
let $F_I$ be the density of $\Omega_0$ relative to the standard
coordinate volume. Define
\[
 \alpha_I=i\partial_I\bar\partial_I\log F_I .
\]
On overlaps the change of logarithm is pluriharmonic, so this is a
global form. It is the negative Ricci form of the volume form.
For $I=J$ the normalization gives $\alpha_J=\omega$.

The coordinates in this formula depend on $I$. To prove continuity
we can compute the same form in fixed smooth frames. Symmetrize $g$ to obtain $\tfrac12(g+g(I\,\cdot,I\,\cdot))$ and multiply it by a
positive function so that its fundamental form has square $\Omega_0$.
Both operations depend smoothly on the pointwise data. By the local
determinant formula, the negative Chern--Ricci form of the resulting
Hermitian metric is $\alpha_I$. Metric compatibility and the formula
$\bar\partial_{I,\bar U}V=[\bar U,V]^{1,0}$ for the $(0,1)$ part
of the Chern connection on $(1,0)$ vectors determine the connection.
In smooth frames its curvature therefore depends continuously on
the tensors and their first two derivatives. Hence
$\alpha_I\to\omega$ smoothly as $I\to J$. In particular $\alpha_I$
is a positive closed $(1,1)$-form for $I$ close to $J$.

\stephead{An equation on an open set}
For a real function $\varphi$ put
$d_I^c\varphi=-\tfrac12d\varphi\circ I$, so that
$dd_I^c\varphi=i\partial_I\bar\partial_I\varphi$ for integrable $I$.
Treat the endomorphism $I$ and the two-form $\alpha$ temporarily as
independent parameters and consider the scalar operator
\[
 \mathcal P(I,\alpha,\varphi)=
 \log\frac{(\alpha+dd_I^c\varphi)^2}{\Omega_0}-\varphi .
\]
The ratio of top forms is positive on an open neighborhood of
$(J,\omega,0)$ in the ambient spaces. Here $I$ need not even square
to $-1$. For $k\ge2$ and $0<\beta<1$, take the three arguments of
$\mathcal P$ in $C^{k+2,\beta}$ and its values in $C^{k,\beta}$.
When we set $\alpha=\alpha_I$, we take $I$ close in $C^{k+4,\beta}$
to allow for the two derivatives used in forming the curvature.
The derivative in the last variable at $(J,\omega,0)$ is
\[
 u\longmapsto
 \frac{2\omega\wedge i\partial_J\bar\partial_Ju}{\omega^2}-u
 =\Delta_\omega u-u .
\]
Here $\Delta_\omega$ is the complex Laplacian with nonpositive
spectrum. The maximum principle gives a trivial kernel, and
self-adjoint elliptic theory and Schauder regularity give an
isomorphism of these H\"older spaces. The implicit function theorem
therefore solves $\mathcal P=0$ continuously near the central data.

\stephead{Restriction to the family}
Now put $\alpha=\alpha_I$ and require $I$ to be integrable.
The small solution makes $\omega_I=\alpha_I+dd_I^c\varphi$
positive and closed, with $\omega_I^2=e^\varphi\Omega_0$.
For smooth data the solution is smooth. Indeed, in a holomorphic
chart differentiating the logarithmic equation once gives a linear
elliptic equation for each first derivative of $\varphi$, with
principal coefficients given by the inverse of the positive
Hermitian matrix of $\omega_I$. Interior Schauder estimates raise
the regularity by one derivative, and iteration gives the claim.
Thus
\[
 \operatorname{Ric}(\omega_I)
 =-\alpha_I-i\partial_I\bar\partial_I\varphi=-\omega_I
\]
as an identity of forms. By uniqueness this is the normalized
solution. We may repeat the argument for each $k$. The neighborhoods
may shrink with $k$, but uniqueness makes the solutions agree on
overlaps. We obtain continuity for each smooth seminorm, hence
continuity in $C^\infty$. The same argument works at any nearby fiber.
\end{proof}

\subsection{The image contains a neighborhood}

Write $\mathsf{E}_-(M)$ for the space of smooth metrics $h$ on
$M$ with $\Ric_h=-h$, and let
$\pi_{\rm met}:\mathsf{E}_-(M)\to\EE(M)$ be the quotient map.
Choose a neighborhood $U$ of $[X]$ in $\MM$ represented by the
local family. All its members have the same underlying smooth
manifold. A biholomorphism pulls the normalized metric back to the
normalized metric by uniqueness, and a change of differentiable
marking leaves the isometry class unchanged. Thus
Lemma~\ref{continuous} gives a continuous map
\[
 F:U\longrightarrow\EE(M),\qquad [X']\longmapsto[g_{X'}].
\]
We must still account for every nearby Einstein metric. Even if
we start with a very small neighborhood of $[X]$, its image will
contain a neighborhood of $[g]$.

\begin{lemma}\label{fullimage}
For every open neighborhood $V\subset U$ of $[X]$, the image
$F(V)$ contains a neighborhood of $[g]$ in $\EE(M)$.
\end{lemma}
\begin{proof}
Work first on the manifold $M$, before passing to isometry
classes. Suppose $\pi_{\rm met}^{-1}(F(V))$ contains no neighborhood
of $g$.
The smooth topology on metrics on a compact manifold is metrizable,
so there would be $h_i\in\mathsf{E}_-(M)$ with
\[
 h_i\longrightarrow g\quad\text{smoothly},\qquad
 [h_i]\notin F(V).
\]
Since $g$ is K\"ahler--Einstein in real dimension four with
nonzero Einstein constant, \cite[Theorem~6.13]{SS} applies.
It gives an $h_i$-parallel orthogonal complex structure $I_i$
for each sufficiently large $i$. If one first uses the unit-volume
normalization in that theorem, rescale continuously to unit volume
and back. The connection is unchanged by each constant scaling.

We have no control yet over the choice of $I_i$. It will suffice
to find a subsequence on which, after a possible change of sign,
$I_i$ converges to $J$. The equation of parallelism gives the
compactness we need.

Orthogonality bounds $I_i$ in $C^0(g)$, since smooth convergence
of the metrics makes their norms uniformly equivalent.
For $P_i=\nabla^{h_i}-\nabla^g$ the equation of parallelism is
\[
 \nabla^g I_i=-[P_i,I_i].
\]
We have $P_i\to0$ in every $C^k(g)$ norm. For $k\ge1$,
differentiating the displayed identity yields the bound
\[
 \|(\nabla^g)^k I_i\|_{C^0}
 \le C_k\sum_{a+b=k-1}
   \|(\nabla^g)^aP_i\|_{C^0}\,
   \|(\nabla^g)^b I_i\|_{C^0}.
\]
Induction gives bounds on all derivatives. Compactness and a diagonal
argument give a smoothly converging subsequence. Its limit is
$g$-parallel, is orthogonal, and squares to $-1$. Lemma~\ref{parallel}
leaves only $J$ and $-J$. In the latter case replace each $I_i$ on
the subsequence by $-I_i$. We now have $I_i\to J$ with the same
metrics $h_i$.

A parallel almost complex structure for a torsion-free connection
is integrable, since its Nijenhuis tensor is a sum of first
covariant derivatives of that structure. Its fundamental form is
parallel and closed. Moreover the negative Ricci form makes the
canonical bundle positive. Hence $(M,I_i)$ is a canonically
polarized surface. The local Kuranishi slice \cite{Kur,Cat} places
integrable structures approaching $J$, after pullback by
diffeomorphisms, in the local family at parameters approaching its
center. In particular $[(M,I_i)]\in V$ eventually. The uniqueness
of the normalized metric now gives $[h_i]=F([(M,I_i)])$, which
contradicts the choice of $h_i$.

It follows that $\pi_{\rm met}^{-1}(F(V))$ contains an open
neighborhood $O$ of $g$ in $\mathsf{E}_-(M)$. The saturation
$\bigcup_{\psi\in\Diff(M)}\psi^*O$ is open, so $\pi_{\rm met}(O)$
is open in the quotient and is contained in $F(V)$.
\end{proof}

\subsection{Injectivity and the topology of the quotient}

\begin{proposition}\label{forget}
Under the three standing hypotheses on $X=(M,J)$, the map
$[X']\mapsto[g_{X'}]$ induces a homeomorphism of germs
\[
 F\colon(\MM,[X])\longrightarrow(\EE(M),[g]).
\]
Furthermore $\Isom(M,g)=\Aut(X)$.
\end{proposition}
\begin{proof}
We first shrink $U$ to settle the ambiguity of sign, then restrict
$F$ to a compact neighborhood to control its inverse.

\stephead{Separating the conjugate surfaces}
Conjugating local analytic families shows that
$c:[X']\mapsto[\overline{X'}]$ is continuous on coarse moduli.
Since $[X]\ne[\overline X]$, separatedness gives disjoint open
neighborhoods $U_1,U_2$ of these points. Replace $U$ by
$U\cap U_1\cap c^{-1}(U_2)$. Then $U\cap c(U)=\varnothing$.

\stephead{Recovering the isomorphism class}
Suppose $F([X_1])=F([X_2])$ for two members of $U$. There is an
isometry between the two metrics. Pulling back the parallel complex
structure of $X_2$ gives a parallel orthogonal complex structure
on $X_1$. By Lemma~\ref{parallel} this is $J_1$ or $-J_1$.
The negative sign would give a biholomorphism from $X_1$ to
$\overline{X_2}$, contradicting the choice of $U$. The positive
sign gives $[X_1]=[X_2]$. The same argument applied to a
self-isometry of $g$ shows it is holomorphic. The converse follows
from uniqueness of $g$, proving the group identity.

\stephead{Continuity of the inverse}
We now have a continuous injection. To get a continuous inverse
near the point of interest, take a compact neighborhood $K$
of $[X]$ in $U$, using local compactness of complex analytic spaces.
The quotient $\EE(M)$ is Hausdorff by the slice theorem
\cite{Ebin}. Indeed, the normalized Einstein locus is saturated in
the space of metrics, and its quotient embeds in the full quotient
because the quotient map on metrics is open. Thus $F|_K$ is a
homeomorphism onto $F(K)$.

Apply Lemma~\ref{fullimage} to $\operatorname{int}K$. There is an
open neighborhood $W$ of $[g]$ contained in
$F(\operatorname{int}K)$. The restriction
\[
 F:\operatorname{int}K\cap F^{-1}(W)\longrightarrow W
\]
is the desired homeomorphism of open neighborhoods.
\end{proof}

\section{Realization and the topology of the examples}\label{sec:examples}

\subsection{Combining the two comparisons}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $Y,C,B,a,b$ by applying Lemma~\ref{fixed} to $(Z,z)$, and
choose a very ample $H$ on $Y$. For every sufficiently large $m$,
choose the six curves by Lemma~\ref{real}. Write $X_m$ for the cover
and $M_m$ for its underlying smooth manifold. Proposition~\ref{param}
gives $\Aut(X_m)=(\Z/2\Z)^3$ and $N_m$ free parameters. By
Remark~\ref{absorb}, $N_m\to\infty$, so we may assume $N_m\ge a$.

The three hypotheses of Section~\ref{sec:recover} now follow in turn.
Equation~\eqref{can} gives ampleness of $K_{X_m}$. Lemma~\ref{sig}
gives negative signature for large $m$. An isomorphism
$X_m\simeq\overline{X_m}$ would give the antiholomorphic automorphism
excluded by Lemma~\ref{real}. For the normalized metric $g_m$,
Proposition~\ref{forget} and \eqref{abs} therefore give
\[
 (\EE(M_m),[g_m])\ \cong_{\rm top}\ (\MM,[X_m])
 \ \simeq\ (Z,z)\times(\C^{s_m},0),
 \qquad s_m=N_m-a+b .
\]
The second comparison is analytic. We use only its underlying
homeomorphism here. Proposition~\ref{forget} also identifies the
full isometry group with the deck group.

Finally $\tau(M_m)\to-\infty$. Choose a subsequence on which the
absolute signatures strictly increase. A diffeomorphism preserves
the signature or changes its sign according as it preserves or
reverses orientation. Thus even as unoriented manifolds the members
of this subsequence are pairwise nondiffeomorphic. Relabel them
$M_j$, with metrics $g_j$ and exponents $s_j$.
\end{proof}

\subsection{Local homology and the obstruction to an orbifold chart}
Return to the two axes. A small ball about the origin in their
union is contractible. So is a ball about the vertex of a linear
quotient. We can distinguish them by comparing each ball with
what is left when we remove its center. For a pointed space
$(T,p)$ write
\[
 \mathcal H_i(T,p)=H_i(T,T\setminus\{p\};\Q).
\]
By excision this group depends only on the pointed neighborhood
germ. We first compute what an orbifold chart permits in top degree.

\begin{lemma}\label{orb}
If $(T,p)$ has the germ of a smooth orbifold of dimension $d\ge2$,
then $\dim_{\Q}\mathcal H_d(T,p)\le1$.
\end{lemma}
\begin{proof}
We can use the stabilizer of a lift of $p$ as the chart group.
Average a local metric over that finite group and take exponential
coordinates at the lift. This identifies the chart germ with
$(\R^d/\Gamma,0)$ for a finite orthogonal group $\Gamma$.
It is the cone on $S^{d-1}/\Gamma$. The cone is contractible and
its punctured complement retracts onto the link. The exact
sequence of the pair therefore identifies its top local homology
with $\widetilde H_{d-1}(S^{d-1}/\Gamma;\Q)$.

There may be fixed points on the sphere, so we give the chain
argument. Take the convex hull of the $\Gamma$-orbits of
$\pm e_1,\ldots,\pm e_d$. It contains the origin in its interior.
Radial projection identifies its boundary equivariantly with the
sphere. In the barycentric subdivision of the boundary, the vertices
of each simplex correspond to a strictly increasing chain of faces.
Order them by the dimensions of those faces. This order is invariant,
and any group element stabilizing a simplex fixes it pointwise.

The quotient has one open cell per orbit of open simplices. With
the ordering just described its cellular chains are the simplicial
chains modulo the relations $\gamma c-c$, with induced boundary
maps. Over $\Q$ these coinvariants form an exact functor. Indeed
averaging over $\Gamma$ identifies coinvariants with invariant
vectors and provides invariant lifts under equivariant surjections.
Taking homology consequently gives
\[
 H_{d-1}(S^{d-1}/\Gamma;\Q)
 \simeq H_{d-1}(S^{d-1};\Q)_{\Gamma}.
\]
On the right we have the coinvariants of a one-dimensional
vector space. An orientation-reversing element kills its generator.
If every element preserves orientation, the generator survives.
In either case the dimension is at most one.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{pure}]
Use the reduced union $Z$ of the $r$ coordinate axes in $\C^r$
at the origin. It is defined over $\Q$ by the equations
$z_i z_j=0$ for $i<j$. Theorem~\ref{main} gives a neighborhood
germ modeled on $Z\times\C^s$. Each branch is a complex
$(s+1)$-plane and any two meet along exactly the same copy of
$\C^s$. Thus all branches have real dimension $d=2s+2$ and their
common intersection has dimension $d-2$.

To compute the local groups, intersect $Z$ with the unit sphere
in $\C^r$. The link $L$ consists of $r$ disjoint circles. Hence
$\widetilde H_1(L;\Q)=\Q^r$ and
$\widetilde H_0(L;\Q)=\Q^{r-1}$, with all other reduced homology
zero. The cone-pair argument gives
$\mathcal H_i(Z,0)=\widetilde H_{i-1}(L;\Q)$.
For the product, the complement of $(0,0)$ is the union of
$(Z\setminus\{0\})\times\C^s$ and
$Z\times(\C^s\setminus\{0\})$. The relative K\"unneth formula
over the field $\Q$ and the local homology of $\R^{2s}$ give
\[
 \mathcal H_i(Z\times\C^s,(0,0))
 \simeq \mathcal H_{i-2s}(Z,0).
\]
For $s=0$ this just means no shift. Thus the nonzero groups are
\[
 \mathcal H_d(\EE(M),p)=\Q^r,\qquad
 \mathcal H_{d-1}(\EE(M),p)=\Q^{r-1}.
\]

Could the orbifold chart have some other dimension $k$? Pass to
its effective linear group and remove the fixed subspaces of all
nonidentity elements. The image of the complement is a dense open
$k$-manifold. In our model the complement of the common subspace is
a dense open $d$-manifold. The two open sets must meet, so invariance
of dimension gives $k=d$. Now Lemma~\ref{orb} contradicts
$\dim_{\Q}\mathcal H_d(\EE(M),p)=r\ge2$.
\end{proof}

\begin{remark}
For $r=2$ the two components of the punctured curve gave us a
class in reduced degree zero. Where did it go when the punctured
product became connected? It now lies in reduced degree $2s$
of the punctured neighborhood, or degree $2s+1=d-1$ of the local
pair. The two circles of the original link account for the two
classes one degree higher. It is this latter pair of classes that
rules out an orbifold chart.
\end{remark}

\subsection{Branches of different dimensions}
A coordinate axis served two purposes in our example. It supplied
a branch, and it fixed the dimension of that branch. We can vary
the dimensions independently by replacing the axes by coordinate
subspaces.

\begin{corollary}\label{mixed}
Let $1\leq d_1<\cdots<d_t$ be integers. For arbitrarily large integers
$s$ there is a point of a negative Einstein moduli space on a closed
four-manifold with the following property. For every sufficiently
small neighborhood the dimensions of its nonempty open subsets
homeomorphic to Euclidean open balls are precisely
\[
   2(s+d_1),\ldots,2(s+d_t).
\]
Here the neighborhoods are open in the moduli space.
\end{corollary}
\begin{proof}
In $\bigoplus_{i=1}^t\C^{d_i}$ take the union of the coordinate
blocks. Products of coordinates from different blocks cut out this
union over $\Q$. Apply Theorem~\ref{main} at the origin. After
multiplication by $\C^s$, the part of each block outside the common
$\C^s$ is open in the union and accumulates at the origin. Every
neighborhood therefore contains open balls of each listed dimension.
Conversely, any nonempty open subset homeomorphic to a Euclidean
ball meets one of those open parts. Invariance of dimension applied
to the intersection forces the ball to have the dimension of that part.
\end{proof}

\subsection{Unit-volume normalization}
Changing the normalization leaves the germs unchanged. In real
dimension four, $\operatorname{Vol}(cg)=c^2\operatorname{Vol}(g)$
and $\Ric_{cg}=\Ric_g$ as covariant tensors for $c>0$. To pass
from $\Ric_g=-g$ to unit volume and back, use
\[
 g\longmapsto\operatorname{Vol}(g)^{-1/2}g,\qquad
 h\longmapsto(-\lambda_h)h \quad
 \big(\Ric_h=\lambda_h h,\ \lambda_h<0\big),
\]
respectively. The scaling formulas show that these maps are
inverse. Both commute with pullback and both are continuous, since
volume varies continuously and $\lambda_h=\tfrac14\operatorname{Scal}_h$.
They induce inverse homeomorphisms on the quotients. Negativity is
open in the unit-volume Einstein locus, so the same germs occur
in the full unit-volume moduli space.

\subsection*{Disclosure}
OpenAI's ChatGPT assisted with the mathematical development, including
the choice of moving branch divisors, the comparison of the two
moduli problems and the local homology argument. It also assisted
with literature searches and drafting. This research draft awaits
independent verification of the proofs and references.

\end{document}